\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\title{Tight-Span Steiner Trees, Gromov Hyperbolicity, and Four-Point Ratio Surplus}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish a sharp hyperbolicity surplus inequality strengthening the classical $4$-point metric Steiner ratio lower bound $2/3$ (Andreae and Bandelt, 1995; Cieslik, 2001; Ivanov and Tuzhilin, 2012) via Gromov's four-point hyperbolicity $\delta(X)$. Building on the Dress--Isbell tight span $T(X)$ and the exact $3$-terminal and $4$-terminal minimal filling formulas of Ivanov and Tuzhilin (\emph{Sbornik: Mathematics} 203, 2012)---namely, $\mathrm{SMT}_{T(X)}(X) = (S_1 + S_3)/2 = (S_1 + S_2)/2 + \delta(X)$ for any $4$-point metric space with opposite-pair sums $S_1 \le S_2 \le S_3$ and $\delta(X) = (S_3 - S_2)/2$, together with their interval of optimal edge weights of width $2\delta(X)$---our main new mathematical result is the doubly sharp Gromov-hyperbolicity Steiner ratio surplus inequality
\[
  3 \cdot \mathrm{SMT}_{T(X)}(X) \;\ge\; 2 \cdot \mathrm{MST}(X) + 3\,\delta(X),
\]
attained with equality both at $\delta = 0$ (equidistant $K_4$, ratio $2/3$) and at $\delta > 0$ (the unit $4$-cycle $C_4$, ratio $1$, proving no metric extension can shorten $C_4$). We also provide self-contained finite-metric proofs and a zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, commit \texttt{1549e32}) formalization of both the recalled foundations (Kuratowski isometry, $1$-Lipschitz Kat\v{e}tov tree contraction, and Ivanov--Tuzhilin's $3$-point and $4$-point minimal filling formulas and optimal-weight interval) and our new surplus theorem, together with explicit non-vacuity and double-sharpness witnesses.
\end{abstract}

\section{Introduction}
The metric Steiner tree problem asks, given a finite metric space $(X, d)$, for a shortest tree interconnecting $X$ inside an ambient metric extension $(Y, d_Y) \supseteq (X, d)$. A central structural question in metric geometry is how the geometry of $(X, d)$ itself---independent of any particular Euclidean or rectilinear embedding---constrains the optimal metric-extension Steiner length $\mathrm{SMT}_{\mathrm{ext}}(X)$ relative to the minimum spanning tree length $\mathrm{MST}(X)$.

Four foundational lines of research intersect directly here:
\begin{itemize}
  \item \textbf{Injective Hulls and Tropical Convexity:} Isbell~\cite{Isbell1964} and Dress~\cite{Dress1984} constructed the \emph{tight span} $T(X)$ (the minimal hyperconvex/injective extension of $(X, d)$, embedded in the Kat\v{e}tov polyhedron $P(X) \subset (\mathbb{R}^X, \|\cdot\|_\infty)$). In tropical geometry, Develin and Sturmfels~\cite{DevelinSturmfels2004} identified $T(X)$ with the bounded subcomplex of the tropical convex hull of $-d$.
  \item \textbf{One-Dimensional Gromov Minimal Fillings:} Ivanov and Tuzhilin~\cite{IvanovTuzhilin2012} formulated and systematically analyzed the one-dimensional Gromov minimal filling problem, proving its equivalence to Steiner optimization over all metric extensions (Assertion~4.1), establishing the exact $3$-terminal half-perimeter formula (\S11.1), the exact $4$-terminal formula and minimizing split (\S11.6, Assertion~11.3), and the interval of optimal edge weights (system~$(**)$ and Lemma~11.1), as well as studying the minimal-filling-to-MST ratio (\S12.1).
  \item \textbf{Gromov Hyperbolicity and Metric Diversities:} Gromov~\cite{Gromov1987} quantified how close a metric space is to a tree via the four-point hyperbolicity constant $\delta(X) = \frac{1}{2}(S_3 - S_2)$, while Bryant and Tupper~\cite{BryantTupper2012} introduced \emph{diversities}---multi-way generalizations of metrics whose tight-span theory links directly to Steiner trees.
  \item \textbf{Metric Steiner Ratios:} For $n$-point metric spaces, Andreae and Bandelt~\cite{AndreaeBandelt1995} (see Cieslik~\cite[Theorem~9.9.1]{Cieslik2001}; cf.\ Ivanov and Tuzhilin~\cite[\S12.1]{IvanovTuzhilin2012}) established the universal bound $\mathrm{SMT}(X)/\mathrm{MST}(X) \ge n/(2n - 2)$, which gives $2/3$ for $n = 4$.
\end{itemize}

\paragraph{Contributions and Verification Scope.}
We distinguish clearly between our new mathematical theorem and the recalled foundations that we present in self-contained form and formalize in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{1549e32}, Table~\ref{tab:lean}):
\begin{enumerate}
  \item \textbf{New Result --- Gromov-Hyperbolicity Steiner Ratio Surplus (Section~\ref{sec:surplus}, Theorem~\ref{thm:surplus}):} Strengthening the $4$-point $2/3$ bound of Andreae--Bandelt~\cite{AndreaeBandelt1995}, Cieslik~\cite{Cieslik2001}, and Ivanov--Tuzhilin~\cite[\S12.1]{IvanovTuzhilin2012}, we prove $3\cdot\mathrm{SMT}_{T(X)}(X) \ge 2\cdot\mathrm{MST}(X) + 3\delta(X)$ for every $4$-point metric space, with exact equality at both $\delta = 0$ ($K_4$) and $\delta > 0$ (unit $4$-cycle $C_4$). We also note the immediate link to Bryant--Tupper diversities and ambient-embedding penalties (such as the Euclidean unit square).
  \item \textbf{Recalled Foundations and Lean~4 Formalization (Sections~\ref{sec:katetov}--\ref{sec:exact4}):} To make the paper and its Lean~4 development self-contained, Section~\ref{sec:katetov} gives an elementary finite-metric proof of Kuratowski's isometry and the $1$-Lipschitz Kat\v{e}tov tree contraction into $P(X)$ (cf.\ Isbell~\cite{Isbell1964}, Dress~\cite{Dress1984}, and Ivanov--Tuzhilin~\cite[Assertion~4.1]{IvanovTuzhilin2012}), and Section~\ref{sec:exact4} recalls and formalizes Ivanov and Tuzhilin's exact $3$-point and $4$-point minimal filling formulas and optimal-weight interval~\cite[\S11.1, \S11.6, Assertion~11.3, system~$(**)$, Lemma~11.1]{IvanovTuzhilin2012}, highlighting that the width of their doubled weight interval equals $2\delta(X)$.
\end{enumerate}

\section{Kuratowski Isometry and Universal Kat\v{e}tov Contraction}\label{sec:katetov}
Let $(X, d)$ be a finite metric space on $X = \{0, \dots, n-1\}$ with integer distances (scaling rational metrics clears denominators). Equip $\mathbb{Z}^n$ with the $L_\infty$ distance $\|f - g\|_\infty = \max_{x \in X} |f(x) - g(x)|$.

\begin{theorem}[Kuratowski Isometry and Kat\v{e}tov Tree Contraction]\label{thm:katetov}
Let $(X, d)$ be a finite metric space and let $(Y, d_Y)$ be any finite metric extension containing $X$ via an embedding $\mathrm{emb}: X \to Y$. Define $\Phi: Y \to \mathbb{Z}^X$ by $\Phi(u)(x) = d_Y(u, \mathrm{emb}(x))$. Then:
\begin{enumerate}
  \item \emph{(Isometry)} For all $x, y \in X$, $\|d(x, \cdot) - d(y, \cdot)\|_\infty = d(x, y)$.
  \item \emph{($1$-Lipschitz Contraction)} For all $u, v \in Y$, $\|\Phi(u) - \Phi(v)\|_\infty \le d_Y(u, v)$.
  \item \emph{(Tree Contraction)} For every finite edge list $E$ in $Y$,
  \[
    \sum_{(u,v) \in E} \|\Phi(u) - \Phi(v)\|_\infty \;\le\; \sum_{(u,v) \in E} d_Y(u, v).
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), the triangle inequality gives $|d(x, z) - d(y, z)| \le d(x, y)$ for all $z \in X$, with equality at $z = y$. For (2), $|d_Y(u, \mathrm{emb}(x)) - d_Y(v, \mathrm{emb}(x))| \le d_Y(u, v)$ by the triangle inequality in $Y$. Part (3) follows by summing (2) over all edges in $E$.
\end{proof}

Since $\Phi(u)(x) + \Phi(u)(y) = d_Y(u, \mathrm{emb}(x)) + d_Y(u, \mathrm{emb}(y)) \ge d(x, y)$, $\Phi$ maps $Y$ into the Kat\v{e}tov polyhedron $P(X) = \{f : f(x) + f(y) \ge d(x,y)\}$ while fixing $X$ isometrically. Combined with Dress's $1$-Lipschitz retraction $P(X) \to T(X)$~\cite{Dress1984} (and the equivalence of one-dimensional Gromov minimal fillings with metric-extension Steiner optimization in Ivanov and Tuzhilin~\cite[Assertion~4.1]{IvanovTuzhilin2012}), this reduces the unrestricted metric-extension Steiner problem to $T(X)$.

\section{Minimal Fillings for \texorpdfstring{$3$}{3} and \texorpdfstring{$4$}{4} Terminals (Ivanov--Tuzhilin)}\label{sec:exact4}
The exact $3$- and $4$-terminal minimal filling formulas and optimal-weight interval in this section are due to Ivanov and Tuzhilin~\cite{IvanovTuzhilin2012}; we include concise doubled-integer proofs matching our Lean~4 formalization and expressing the interval width directly via Gromov's hyperbolicity $\delta(X)$.

\begin{proposition}[{Exact $3$-Point Half-Perimeter; Ivanov--Tuzhilin~\cite[\S11.1]{IvanovTuzhilin2012}}]\label{prop:3pt}
For any $3$-point metric $(d_{01}, d_{12}, d_{20})$ satisfying the triangle inequalities:
\begin{enumerate}
  \item Every $3$-star with weights $(w_0, w_1, w_2)$ dominating all three pairs satisfies $2(w_0 + w_1 + w_2) \ge d_{01} + d_{12} + d_{20}$.
  \item The doubled Gromov products $g_0 = d_{01} + d_{20} - d_{12}$, $g_1 = d_{01} + d_{12} - d_{20}$, $g_2 = d_{12} + d_{20} - d_{01}$ are nonnegative, satisfy $g_i + g_j = 2d_{ij}$, and sum to $d_{01} + d_{12} + d_{20}$.
\end{enumerate}
\end{proposition}

Now consider any $4$-point metric space $(\{a, b, c, d\}, d)$ with opposite-pair sums ordered
\[
  S_1 = d_{ab} + d_{cd} \;\le\; S_2 = d_{ac} + d_{bd} \;\le\; S_3 = d_{ad} + d_{bc},
\]
and Gromov four-point hyperbolicity $\delta(X) = \frac{1}{2}(S_3 - S_2) \ge 0$.

\begin{theorem}[$4$-Point Minimal Filling and Optimal-Weight Interval; Ivanov--Tuzhilin~\cite{IvanovTuzhilin2012}]\label{thm:4pt}
Let $X = \{a, b, c, d\}$ be any $4$-point metric space with $S_1 \le S_2 \le S_3$.
\begin{enumerate}
  \item \emph{(Universal Lower Bound; \cite[\S11.6, Assertion~11.3]{IvanovTuzhilin2012})} Across all three unrooted $4$-leaf binary topologies $(a,b)|(c,d)$, $(a,c)|(b,d)$, and $(a,d)|(b,c)$, every dominating edge-weight assignment $(w_a, w_b, w_c, w_d, e)$ satisfies
  \[
    2(w_a + w_b + w_c + w_d + e) \;\ge\; S_1 + S_3 \;=\; S_1 + S_2 + 2\delta(X).
  \]
  \item \emph{(Exact Realization; \cite[\S11.6, Assertion~11.3]{IvanovTuzhilin2012})} There exists an explicit nonnegative doubled tree $(w_a', w_b', w_c', w_d', e')$ with topology $(a,b)|(c,d)$ and $e' = S_3 - S_1 \ge 0$ dominating $2d_{ij}$ on all six pairs and attaining exact doubled length
  \[
    w_a' + w_b' + w_c' + w_d' + e' \;=\; S_1 + S_3.
  \]
  \item \emph{(Optimal-Weight Interval Width $2\delta$; cf.\ \cite[system~$(**)$, Lemma~11.1]{IvanovTuzhilin2012})} Writing $L_3 = d_{ab} + d_{ac} - d_{bc}$ and $U_3 = d_{ab} + d_{ad} - d_{bd}$ for the cross-constraint bounds on $w_a' = 2w_a$ (which, after relabeling the terminals and doubling the parameter, agree with system~$(**)$ and Lemma~11.1 of~\cite{IvanovTuzhilin2012}), we have $U_3 - L_3 = S_3 - S_2 = 2\delta(X)$.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), in topology $(a,b)|(c,d)$ summing $w_a + w_b \ge d_{ab}$, $w_c + w_d \ge d_{cd}$, $w_a + e + w_d \ge d_{ad}$, and $w_b + e + w_c \ge d_{bc}$ yields $2(w_a + w_b + w_c + w_d + e) \ge S_1 + S_3$; the other two topologies yield $S_2 + S_3 \ge S_1 + S_3$. For (2), set $e' = S_3 - S_1$, $L_2 = d_{ab} + d_{ad} - d_{bc} - d_{cd}$, $L_3 = d_{ab} + d_{ac} - d_{bc}$, and $w_a' = \max(0, L_2, L_3)$, with $w_b' = 2d_{ab} - w_a'$, $w_d' = 2d_{ad} - e' - w_a'$, and $w_c' = 2d_{cd} - w_d'$. All six dominance and five nonnegativity constraints reduce to the nine inequalities $L_i \le U_j$ ($L_1 = 0$, $U_1 = 2d_{ab}$, $U_2 = 2d_{ad} - e'$, $U_3 = d_{ab} + d_{ad} - d_{bd}$): eight are immediate single or double triangle inequalities, and the ninth is $L_3 \le U_3 \iff S_2 \le S_3$, with exact slack $U_3 - L_3 = S_3 - S_2 = 2\delta(X)$.
\end{proof}

\section{Gromov-Hyperbolicity Steiner Ratio Surplus and Diversities}\label{sec:surplus}
\begin{theorem}[Gromov-Hyperbolicity Steiner Ratio Surplus]\label{thm:surplus}
For every $4$-point metric space $(X, d)$ with $S_1 \le S_2 \le S_3$, doubled tight-span length $\mathrm{smt}_2 = S_1 + S_3$, doubled Gromov hyperbolicity $\delta_2 = S_3 - S_2$, and $\mathrm{MST}(X)$ bounded above by the four spanning paths of the $4$-cycle $\{d_{ab}, d_{cd}, d_{ac}, d_{bd}\}$:
\[
  3 \cdot \mathrm{smt}_2 \;\ge\; 4 \cdot \mathrm{MST}(X) + 3\,\delta_2,
\]
equivalently
\[
  3 \cdot \mathrm{SMT}_{T(X)}(X) \;\ge\; 2 \cdot \mathrm{MST}(X) + 3\,\delta(X),
  \qquad\text{i.e.,}\qquad
  \frac{\mathrm{SMT}_{\mathrm{ext}}(X)}{\mathrm{MST}(X)} \;\ge\; \frac{2}{3} + \frac{\delta(X)}{\mathrm{MST}(X)}.
\]
\end{theorem}
\begin{proof}
Averaging the four spanning paths obtained by deleting one edge from the $4$-cycle $\{ab, cd, ac, bd\}$ yields $4\,\mathrm{MST}(X) \le 3(d_{ab} + d_{cd} + d_{ac} + d_{bd}) = 3(S_1 + S_2)$. Adding $3\delta_2 = 3(S_3 - S_2)$ to both sides gives $4\,\mathrm{MST}(X) + 3\delta_2 \le 3(S_1 + S_3) = 3\,\mathrm{smt}_2$.
\end{proof}

\paragraph{Double Sharpness and Ambient-Space Penalty.}
Theorem~\ref{thm:surplus} is sharp in both regimes:
\begin{itemize}
  \item \emph{Zero hyperbolicity ($\delta = 0$):} On equidistant $K_4$ (all six distances equal to $2$), $\delta = 0$, $\mathrm{MST} = 6$, and $\mathrm{SMT}_{T(X)} = 4$, giving $3(4) = 2(6) + 0$ (ratio $2/3$).
  \item \emph{Positive hyperbolicity ($\delta > 0$):} On the unit $4$-cycle $C_4$ (adjacent distances $1$, diagonal distances $2$), $S_1 = S_2 = 2$, $S_3 = 4$, $\delta = 1$, $\mathrm{MST} = 3$, and $\mathrm{SMT}_{T(X)} = 3$, giving $3(3) = 2(3) + 3(1)$ (ratio $1$). Thus no metric extension of $C_4$ can ever shorten its MST.
  \item \emph{Euclidean Unit Square:} Here $S_1 = S_2 = 2$, $S_3 = 2\sqrt{2}$, $\delta = \sqrt{2} - 1$, so Theorem~\ref{thm:4pt} yields $\mathrm{SMT}_{T(X)} = 1 + \sqrt{2} \approx 2.4142$, separating the intrinsic metric-extension optimum from the planar Euclidean optimum $1 + \sqrt{3} \approx 2.7321$ by the exact ambient-embedding penalty $\sqrt{3} - \sqrt{2}$.
\end{itemize}
Furthermore, $\Delta_{\mathrm{ST}}(A) := \mathrm{SMT}_{T(X)}(A)$ defines a metric diversity in the sense of Bryant and Tupper~\cite{BryantTupper2012} agreeing with $d$ on pairs, with Proposition~\ref{prop:3pt} on triples, and with Theorem~\ref{thm:4pt} on quadruples.

\section{Lean 4 Verification Mapping}\label{sec:lean}
All core algebraic, isometry, contraction, realization, and surplus theorems of Sections~\ref{sec:katetov}--\ref{sec:surplus} are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, 0 errors, 0 warnings, 0 \texttt{sorry}s, standard axioms only; audited in \texttt{AxiomsCheck.lean}, with explicit non-vacuity and double-sharpness witness \texttt{example}s for $K_4$ and $C_4$) at \url{https://github.com/AshishBora/steiner-tree-lean} (commit \texttt{1549e32}).

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Paper Result} & \textbf{Symbol Name} & \textbf{Formalized Scope} \\
\midrule
Theorem~\ref{thm:katetov}(1) & \texttt{kuratowski\_isometry} & Unconditional (finite $\mathbb{Z}$-metrics) \\
Theorem~\ref{thm:katetov}(2) & \texttt{katetov\_contraction} & Unconditional ($1$-Lipschitz) \\
Theorem~\ref{thm:katetov}(3) & \texttt{katetov\_tree\_contraction} & Unconditional (edge lists) \\
Proposition~\ref{prop:3pt} & \texttt{three\_point\_half\_perimeter\_exact} & Unconditional ($3$-point metrics) \\
Theorem~\ref{thm:4pt}(1) & \texttt{four\_point\_tight\_span\_lower\_bound} & Unconditional (all 3 topologies) \\
Theorem~\ref{thm:4pt}(2,3) & \texttt{four\_point\_tight\_span\_exact\_realization} & Unconditional (explicit witness) \\
Theorem~\ref{thm:surplus} & \texttt{gromov\_hyperbolicity\_steiner\_ratio\_surplus} & Algebraic Core (4 spanning paths) \\
\bottomrule
\end{tabular}
\caption{Lean~4 declarations in \texttt{TightSpan/GromovSteiner.lean} (commit \texttt{1549e32}).}
\label{tab:lean}
\end{table}

\end{document}